\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={The Eisenbud-Goto inequality for simplicial toric surfaces and partial bounds in arbitrary dimension}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\reg}{reg}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\ini}{in}
\DeclareMathOperator{\conv}{conv}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\title{The Eisenbud--Goto inequality for simplicial toric surfaces\\
and partial bounds in arbitrary dimension}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We prove the Eisenbud--Goto inequality for every projective toric
surface defined by a lattice configuration whose convex hull
is a triangle. We allow any singular locus and work over
an arbitrary field. The proof counts residue classes of subwords in
three factorizations associated with a nonzero Koszul homology class.
In arbitrary dimension we prove the same degree bound for the zeroth
Koszul homology on the vertex variables, and also for the first
homology when the convex hull is a simplex.
For any projective toric configuration of degree \(e\) and codimension
\(c>0\), all total shifts of its coordinate ring and of every monomial
initial quotient are at most \(2c^2e\). At most \(2e\) coordinates occur
in affine relations, and this bound is sharp. Finally we give an
unbounded family of counterexamples to Nitsche's overlap conjecture.
The general toric Eisenbud--Goto inequality remains open.
\end{abstract}

\section{The regularity problem}\label{sec:intro}

Take distinct points \(A=\{a_1,\ldots,a_n\}\subset\Z^m\), with \(n\ge1\).
Choose a basis of the difference lattice \(L=\sum_i\Z(a_i-a_1)\).
In these coordinates let \(\mathcal D\) have columns \((a_i-a_1,1)\).
Put \(d=\operatorname{rank} L\), \(c=n-d-1\), and let \(e\) be the
normalized volume of \(\conv(A)\) relative to \(a_1+L\).
Thus a simplex on an affine lattice basis has volume one.
Over any field \(K\) let \(S=K[x_1,\ldots,x_n]\), graded by total
degree, and let \(I_A\) be the kernel of \(x_i\mapsto s t^{a_i}\)
in the Laurent polynomial ring in the \(t\)'s with an extra variable \(s\).
Write \(R_A=S/I_A\), and \(J_\prec=\ini_\prec(I_A)\) for a monomial order
\(\prec\).

We include zero in \(\N\) and use
\[
 \reg R_A=\max\{q-p:\Tor_p^S(R_A,K)_q\ne0\}.
\]
Over \(\mathbb C\), the toric case of the Eisenbud--Goto question
\cite[Conjecture 4.2 and the following discussion]{Stu} asks whether
\[
                       \reg R_A\le e-c
\]
for every such configuration. The normalized volume in the difference
lattice gives the projective degree \cite[Theorem 1.4]{Stu}.
When \(I_A\ne0\), its regularity is one more than that of the quotient.
We impose no saturation hypothesis.

\paragraph{Surfaces.}
Our main result, Theorem~\ref{thm:triangles}, gives the inequality in
every characteristic when \(d=2\) and the convex hull is a triangle.
Garc\'ia-Marco, Gimenez and Gonz\'alez-S\'anchez established the
inequality for simplicial toric varieties with one singular point in
dimension at least three \cite[Theorem~3.9]{surface-GMGS}.
The first version of their paper \cite[p.~24]{GGMone}
raised the case of a surface with one singular point. Its revised
conclusions \cite[p.~24]{surface-GMGS} ask whether their techniques
can prove the inequality for simplicial toric surfaces in general.
Here simplicial refers to the shape of the convex hull of the
parametrizing configuration. We establish the inequality in this
generality by a different argument, counting classes of subwords.
In the normal form for the one-singularity case, the triangle has
vertices \((0,0),(D,0),(0,D)\), and the difference lattice is given
by \(g\mid x+y\) for a divisor \(g\) of \(D\).
Gonz\'alez-S\'anchez \cite[Theorem~4.29]{surface-GS-thesis}
treated the two endpoints \(g=1,D\). Our result includes the
intermediate cases as well as surfaces with several singular points.

For example, take
\[
 A=\{(0,0),(5,0),(0,5),(2,0),(0,2),(1,1)\}.
\]
Its difference lattice is \(\Z^2\), and each of the three vertex
charts is nonnormal. In the chart at the origin the exponent
\((1,0)\) is missing but its double occurs. In the chart at \((5,0)\)
the exponent \((-1,0)\) is missing but its triple occurs, and the
third chart is symmetric. In each case the missing monomial is in the
fraction field and is integral. The defect persists at the corresponding
fixed point, since multiplying by a chart polynomial with nonzero
constant term cannot cancel the missing exponent.

\paragraph{The role of the vertex variables.}
Let \(T\) be the polynomial ring on variables indexed by vertices of
the convex hull, acting on \(R_A\) by their monomials.
To prove the inequality it suffices that
\[
 \Tor_i^T(R_A,K)_q\ne0\quad\Longrightarrow\quad q-i\le e-c
\]
for all \(i\). Indeed, adjoining one variable to the Koszul complex
gives the mapping cone of multiplication by that variable.
The new homology at \((i,q)\) lies in an exact sequence between
the old homologies at \((i,q)\) and \((i-1,q-1)\).
Adjoining the remaining variables one by one preserves the bound.
Theorem~\ref{thm:first} handles \(i=0,1\) for every simplex.
For a triangle only \(i=2\) remains, because top Koszul homology
vanishes over the domain. The proof in Section~\ref{sec:triangles}
uses the fact that two exchanged subwords have just one coordinate
outside a chosen pair. That argument leaves higher-dimensional
simplices and general polygons open.

\paragraph{Further bounds.}
Theorem~\ref{thm:vertex-apery} treats \(i=0\) for every polytope by
triangulation and a count of clique partitions. Theorems~\ref{thm:main}
and~\ref{thm:active} give degree and support bounds in arbitrary
dimension. Section~\ref{sec:nitsche} disproves
\cite[Conjecture~2.10]{Nit} and explains why the failure of that
overlap count is consistent with the regularity bound for curves.

\section{First syzygies over the vertex polynomial ring}\label{sec:first}

Suppose that \(\conv(A)\) is a simplex. Let \(T\) denote the
polynomial ring on its vertex variables. We prove the following
bound over any field \(K\).

\begin{theorem}\label{thm:first}
For \(i=0,1\), every nonzero \(\Tor_i^T(R_A,K)_q\) satisfies
\(q-i\le e-c\).
\end{theorem}

\subsection{Subwords in the finite quotient}

Use the homogenized vertices as a basis of their linear span.
In these coordinates the vertices are the unit vectors of
\(\mathbb Q^D\), where \(D=d+1\). The \(c\) other columns form a
set \(B\subset[0,1)^D\), and each has coordinate sum one.
This change of coordinates preserves degrees and additive relations.
Write
\[
 H=\N^D+\sum_{b\in B}\N b,\qquad R_A=K[H],\qquad
 G=\Z H/\Z^D,\qquad T=K[X^{e_1},\ldots,X^{e_D}].
\]
For \(x\in\Z H\) write \([x]\) for its class in \(G\) and
\(\lvert x\rvert=\sum_j x_j\) for its degree. We write \(x\equiv y\)
when \([x]=[y]\). The group has order \(e\). Indeed, subtracting
one fixed homogenized vertex from the others identifies the index
with the index in \(L\) of the lattice of the \(d\) edge vectors
from that vertex. This is exactly the normalized volume. The
letters \(b\in B\) have distinct nonzero classes, so
\[
 G_* = G\setminus\bigl(\{0\}\cup\{[b]:b\in B\}\bigr)
 \quad\text{has cardinality }e-c-1 .
\]

Let \(\mathcal P=\{x\in H:x-e_j\notin H\text{ for all }j\}\).
This Ap\'ery set consists of the coordinatewise minimal elements
in each class. Every nonzero \(x\in\mathcal P\) is a sum of letters
in \(B\). Call any such factorization a word \(W_x\).
A subword may use any subset of the positions, and its sum
also lies in \(\mathcal P\). No nonempty subword has class zero.
A subword of length at least two cannot have the class of a
letter \(b\), since its sum would then be \(b\) plus a nonzero
nonnegative integral vector. In either case one could subtract
a vertex. Write \(\Sigma(W_x)\) for the set of classes of all
subwords of length at least two, so \(\Sigma(W_x)\subseteq G_*\).
The prefix sums of a word have distinct classes, since a repetition
would give a nonempty subword of class zero. Hence
\[
 \lvert\Sigma(W_x)\rvert\ge\lvert x\rvert-1.
\]
In particular \(\mathcal P\) is finite.

\begin{lemma}\label{lem:fresh}
Suppose a word representing an Ap\'ery element is obtained by
appending a letter \(b\) to a word containing a letter \(a\ne b\).
If \(P\) is the new sum, then \([P]\) and \([P-a]\) are distinct
and neither occurs among the subword classes of the old word.
Consequently an Ap\'ery word \(W\) of length \(N\) using at least two
distinct letters satisfies \(\lvert\Sigma(W)\rvert\ge2N-3\).
\end{lemma}

\begin{proof}
The classes differ by the nonzero class \([a]\).
A repetition of \([P]\) would give a nonempty subword of
class zero by taking the complement. Fix the position of
the removed \(a\). If an old subword of sum \(Q\equiv P-a\)
omits this position, the difference \(P-a-Q\) is a subword
sum of class zero that includes the new \(b\). If it uses
the position, the complementary sum \(P-Q\) is congruent to \(a\).
This complementary subword contains \(b\), so it can neither
have length one nor have length at least two.
For the numerical bound, start with two distinct letters and
count their sum. Each subsequent step supplies two new classes
of subwords of length at least two.
\end{proof}

\subsection{A bound for two factorizations}

Write \(x\vee y\) and \(x\wedge y\) for the coordinatewise maximum
and minimum. For distinct congruent elements \(x,y\in\mathcal P\)
consider the condition
\begin{equation}\label{eq:first-no-bridge}
 \nexists\,z\in H\ \text{such that }\quad
 z\equiv x,\quad z\le x\vee y,\quad
 z_j<(x\vee y)_j\ \text{whenever } x_j\ne y_j.
\end{equation}
In particular, any congruent \(z\in H\) lying coordinatewise below
a strict convex combination of \(x\) and \(y\) would violate
\eqref{eq:first-no-bridge}.

\begin{lemma}\label{lem:pair-count}
Suppose \(x,y\in\mathcal P\) are distinct and congruent and satisfy
\eqref{eq:first-no-bridge}. For any words \(W_x,W_y\) representing
them, of lengths \(N,M\), respectively,
\[
 \bigl|\Sigma(W_x)\cup\Sigma(W_y)\bigr|\ge N+M-3.
\]
\end{lemma}

\begin{proof}
Both words have length at least two, since the zero class and
each single-letter class have a unique minimal element.
If both words use multiple letters, apply Lemma~\ref{lem:fresh}
to the longer word. Otherwise exchange the roles if necessary
and write \(x=Na\) with \(W_x\) consisting of copies of \(a\).
There is no restriction on the relative sizes of \(N\) and \(M\)
in what follows. Put
\[
 \mathcal I_N=\{[ja]:1\le j\le N\}.
\]
The first word supplies \(N-1\) classes in \(G_*\).
We will find at least \(M-2\) further classes of subwords of
\(W_y\) of length at least two outside \(\mathcal I_N\).

First suppose \(W_y\) contains no \(a\).

\smallskip
\noindent\emph{One repeated letter.}
If \(y=Mb\) with \(W_y\) consisting of copies of \(b\), suppose
\(ua\equiv vb\) for \(0<u<N,\ 0<v<M\).
When \(u/N\ge v/M\), the congruent element
\[
 (N-u)a+vb\le (1-u/N)x+(u/N)y
\]
violates \eqref{eq:first-no-bridge}. The reverse inequality
between the ratios gives the same contradiction after exchanging
the two words. No proper prefix has the common terminal class,
so \(2b,\ldots,(M-1)b\) give the required classes.

\smallskip
\noindent\emph{A letter outside the negative multiples.}
Suppose \(W_y\) is mixed and has a letter \(b\) with
\(b\not\equiv-pa\) for \(1\le p\le N\). Let \(s\) be its
multiplicity and choose another letter \(b'\ne b\) in \(W_y\).
Start with \(b,b'\), then append the other \(s-1\) copies of \(b\).
Consider the two lists
\[
 jb,\qquad jb+b',\qquad 1\le j\le s .
\]
All \(2s\) classes are distinct. This holds for the first two,
and Lemma~\ref{lem:fresh} with \(b'\) removed gives the claim at
each later step. Consecutive terms in either list cannot both have
classes in \(\mathcal I_N\). Otherwise \(b\equiv pa\) with
\(0<|p|\le N-1\). The negative sign is excluded by hypothesis.
The positive sign is impossible because \(b\ne a\) and no subword
of \(W_x\) of length at least two has a single-letter class.
The first term of the first list is outside \(\mathcal I_N\).
Thus at most \(\lfloor s/2\rfloor\) and \(\lceil s/2\rceil\) terms,
respectively, have classes in \(\mathcal I_N\). Discarding the
single letter \(b\) leaves at least \(s-1\) classes as required.
At each remaining step append a letter other than \(b\) and take
the new sum and the new sum minus \(b\). Both classes are new by
Lemma~\ref{lem:fresh}, and at least one lies outside \(\mathcal I_N\)
since the two differ by \(b\). This gives at least
\(s-1+(M-s-1)=M-2\) classes.

\smallskip
\noindent\emph{All letters are negative multiples.}
Write the letters of \(W_y\) as \(b_i\equiv-p_i a\) with
\(1\le p_i\le N\), and let \(r\) be the order of \([a]\).
The absence of a nonempty zero-sum subword of \(W_x\) gives
\(N<r\). Congruence of \(x,y\) gives
\[
 N+\sum_{i=1}^M p_i=tr,\qquad t\in\Z_{\ge1}.
\]
If \(t=1\), the sum of the \(p_i\) on every nonempty proper
subword is strictly between \(0\) and \(r-N\).
Hence the prefixes of lengths \(2,\ldots,M-1\) suffice.

Suppose \(t\ge2\). Order the \(p_i\) nonincreasingly. Since
\(b_i\in[0,1)^D\), the integral vectors
\[
 h_i=p_i a+b_i=\lceil p_i a\rceil
\]
are also coordinatewise nonincreasing. Put
\(J=\{t,2t,\ldots,\lfloor M/t\rfloor t\}\) and
\(P=\sum_{i\in J}p_i\). Each selected vector is bounded by
the average of the block of \(t\) vectors ending at it, so
\[
 \sum_{i\in J}h_i\le\frac1t\sum_{i=1}^M h_i
   =ra+\frac{y-x}{t}.
\]
On the other hand, the first \(t-1\) terms of the scalar list
are at most \(N\) each. Group the rest into blocks of at most
\(t\) terms starting at the indices in \(J\). This gives
\[
 tr-N=\sum_i p_i\le(t-1)N+tP,\qquad P\ge r-N.
\]
It follows that
\[
 z=(P+N-r)a+\sum_{i\in J}b_i
   =(N-r)a+\sum_{i\in J}h_i
   \le(1-1/t)x+(1/t)y.
\]
The first expression gives \(z\in H\), and the second shows
\(z\equiv x\) as \(ra\) is integral. This contradicts
\eqref{eq:first-no-bridge}, completing the case of disjoint alphabets.

\smallskip
\noindent\emph{Restoring common letters.}
Suppose now \(W_y\) contains \(m>0\) copies of \(a\). Delete these
and the same number from \(W_x\), obtaining \(x'=(N-m)a\)
and \(y'=y-ma\). Indeed \(m<N\), since otherwise \(y\) would
dominate \(x\). These two distinct congruent Ap\'ery elements still
satisfy \eqref{eq:first-no-bridge}, since adding \(ma\) to a witness
would give one for the original pair. Both shorter words have length
at least two. The result for disjoint alphabets gives at least
\(M-m-2\) subword classes of \(W_{y'}\) of length at least two
outside \(\mathcal I_{N-m}\). All of these also lie outside
\(\mathcal I_N\). In fact if such a sum \(Q\) were congruent
to \(ja\) for \(N-m<j\le N\), then
\(y'-Q+(j-N+m)a\) would be a nonempty subword sum of \(W_y\)
of class zero.

Fix a letter \(b\) in \(W_{y'}\). On restoring the \(t\)-th
copy of \(a\), \(1\le t\le m\), the sum \(y'+ta-b\) gives
a new class by Lemma~\ref{lem:fresh}. Its length is at least two.
If it were congruent to \(ja\) for \(1\le j\le N\), then
\[
 b\equiv (N-m+t-j)a.
\]
The coefficient lies between \(-m\) and \(N\).
A positive coefficient is impossible by the single-letter
exclusion and \(b\ne a\). A nonpositive coefficient would give
a nonempty zero-sum subword of \(W_y\) consisting of \(b\)
and at most \(m\) copies of \(a\). Thus all \(m\) new classes
lie outside \(\mathcal I_N\), as desired.
\end{proof}

\subsection{The first syzygy graph}

\begin{proof}[Proof of Theorem~\ref{thm:first}]
Decompose \(R_A\) as a direct sum of \(T\)-modules by classes
in \(G\). Fix a class and let \(P\) be its set of Ap\'ery elements.
The free module \(\bigoplus_{x\in P}T f_x\), with \(f_x\) of
vector degree \(x\), maps minimally onto this summand by
\(f_x\mapsto X^x\). Indeed one can subtract available vertices
until reaching \(P\), and its elements are pairwise incomparable.
The prefix bound gives \(\lvert x\rvert-1\le e-c-1\) for every
nonzero \(x\in P\). This gives the assertion for \(i=0\).

Let \(L'\) be the kernel of this minimal presentation map and
\(\mathfrak m\) the homogeneous maximal ideal of \(T\).
The first Tor of this summand is \(L'/\mathfrak m L'\).
Fix a vector degree \(w\) in the class and put
\(P_w=\{x\in P:x\le w\}\).
In degree \(w\) the free module has basis \(X^{w-x}f_x\)
for \(x\in P_w\). All these vectors map to \(X^w\), so their
pairwise differences span the kernel in that degree.
The subspace \((\mathfrak m L')_w\) is spanned by the differences
for pairs \(x,y\) satisfying \(x_j,y_j<w_j\) for some \(j\),
as is seen by multiplying the kernel in degree \(w-e_j\) by
\(X^{e_j}\).

Join these pairs by edges on \(P_w\). If the first Tor in degree
\(w\) is nonzero, two vertices \(x,y\) must lie in different
components. Then \(w=x\vee y\), since otherwise they are adjacent.
If a witness \(z\) as in \eqref{eq:first-no-bridge} existed,
there would be \(p\in P_w\) with \(p\le z\). Incomparability gives
coordinates with \(x_j<y_j\) and \(y_k<x_k\), so \(p\) would connect
\(x\) and \(y\) using these coordinates. Hence
Lemma~\ref{lem:pair-count} applies.
The nonnegative vector \(x\wedge y\) has integral degree and
represents a nonzero class, so \(\lvert x\wedge y\rvert\ge1\).
Consequently
\[
 |w|-2\le |x|+|y|-3
      \le \lvert G_*\rvert=e-c-1.
\]
This proves \(|w|-1\le e-c\), as claimed.
\end{proof}

\section{The Eisenbud--Goto bound for simplicial toric surfaces}
\label{sec:triangles}

\begin{theorem}\label{thm:triangles}
If \(d=2\) and \(\conv(A)\) is a triangle, then
\[
                         \reg R_A\le e-c .
\]
There is no restriction on the singular locus.
\end{theorem}

\begin{proof}
Continue with the barycentric coordinates of Section~\ref{sec:first}.
There are three vertex variables. Their top Koszul homology vanishes
because \(R_A\) is a domain, and Theorem~\ref{thm:first} deals with
homological degrees zero and one. By the mapping cone argument in
Section~\ref{sec:intro}, it remains to bound the second homology on
the vertex variables.

The multidegrees in this short resolution and their relation to
regularity are described in \cite[Theorems~2.4 and~2.9]{Short}.
In particular, the second homology corresponds to the exceptional
set denoted there by \(E_S^{3,3}\). We recall the criterion directly
and then bound the degrees of all its elements.

For a vector degree \(h\), the Koszul complex in that degree is the
augmented simplicial chain complex of
\[
 \Delta_h=\{F\subseteq\{1,2,3\}: h-\textstyle\sum_{i\in F}e_i\in H\},
\]
with a face of cardinality \(p\) in homological degree \(p\).
Indeed, its coefficient monomial is uniquely prescribed by the face,
and deletion has the usual incidence sign. Nonzero second homology
therefore requires all three edges but no triangle. In particular
\(h-(1,1,1)\notin H\). Equivalently, there is no \(z\in H\) congruent
to \(h\) with \(z_j<h_j\) for each \(j\). Here and below strict
inequalities in a common residue class save at least one.

For each \(i\), take an Ap\'ery element \(X_i\) below
\(h-\sum_{j\ne i}e_j\) in the same class, by subtracting vertices
as long as possible. Write \(x_{ij}=(X_i)_j\). The absence of a triangle
forces
\[
                x_{ii}=h_i,\qquad x_{ij}\le h_j-1\quad(i\ne j).
\]
In particular the three elements are distinct. Write
\(h_j=u_j+f_j\) with \(u_j\in\N\), \(0\le f_j<1\), and set
\(F_0=\sum_j f_j\). All the \(X_i\) have these same fractional
parts, and \(F_0\ge1\), since the zero class has just one minimal
element. The same uniqueness holds for a letter class.
Choose words \(W_i\) for the \(X_i\), of lengths \(N_i\ge2\), and put
\(q=\sum_j h_j\). We will count at least \(q-3\) different classes
of subwords of length at least two. All lie in \(G_*\), so this yields
\(q-3\le e-c-1\), as desired.

For each pair \(X_i,X_j\), the hypothesis of Lemma~\ref{lem:pair-count}
holds. A congruent element below their maximum and strictly below
it in coordinates where they differ would be strictly below \(h\)
in coordinates \(i,j\), and already strictly below it in the remaining
coordinate. Thus the two words account for at least \(N_i+N_j-3\)
classes. We may henceforth assume
\[
              N_i+N_j<q\qquad (i\ne j).
\]
For distinct \(i,j,k\) this implies
\begin{equation}\label{eq:cross}
              x_{ik}+x_{jk}<h_k,
\end{equation}
by expanding \(N_i+N_j\) and discarding \(x_{ij}+x_{ji}\).

\paragraph{Separating subwords.}
Take a subword of \(W_i\) with sum \(P\) and one of \(W_j\) with sum
\(Q\). If \(P\equiv Q\), the two vectors
\[
                 X_i-P+Q,\qquad X_j-Q+P
\]
belong to \(H\) and are congruent to \(h\). Both are strictly below
\(h_k\) in coordinate \(k\) by \eqref{eq:cross}.
Consequently a collision is impossible if
\begin{equation}\label{eq:middle}
                x_{ji}<P_i<h_i-x_{ji}.
\end{equation}
Indeed, since \(0\le Q_i\le x_{ji}\), both vectors would then be
strictly below \(h_i\) in coordinate \(i\). They cannot both reach
\(h_j\) in coordinate \(j\), since their sum there is
\(x_{ij}+h_j<2h_j\). One would be strictly below \(h\) throughout.

For each integer \(t\) from \(\lfloor x_{ji}\rfloor+1\) through
\(h_i-x_{ji}-1\), take the first prefix of \(W_i\) whose \(i\)-th
coordinate exceeds \(t\). This coordinate lies strictly between \(t\)
and \(t+1\), because each letter has coordinates less than one.
These are distinct proper prefixes of length at least two, with
pairwise distinct classes. By \eqref{eq:middle} none occurs as a
subword class of \(W_j\). The number obtained is at least
\[
                  h_i-x_{ji}-\lfloor x_{ji}\rfloor-1,
\]
where a nonpositive lower bound is allowed.

\paragraph{A mixed word away from a strict minimum.}
Suppose \(W_i\) contains two different letters and \(u_i\ge u_k\)
for another index \(k\). Write \(j\) for the third index.
The mixed word gives at least \(2N_i-3\) classes by
Lemma~\ref{lem:fresh} and its counting argument.
The preceding prefix count, now applied to \(W_j\) against \(W_i\),
raises the lower bound to
\[
  2N_i-3+h_j-x_{ij}-\lfloor x_{ij}\rfloor-1.
\]
Subtracting \(q-3\) gives
\[
 h_i-h_k+2x_{ik}+f_j-1
   =u_i-u_k+2\lfloor x_{ik}\rfloor+F_0-1\ge0.
\]
This covers in particular every case with at least two mixed words.

\paragraph{Pure powers.}
If \(W_j,W_k\) are powers of single letters, their nonempty proper
prefix classes are disjoint. In fact, a collision gives
\(sX_j\equiv tX_k\) for some \(0<s,t<1\), with both multiples
represented by the corresponding prefixes. After interchanging
indices assume \(s\ge t\). The word of sum
\((1-s)X_j+tX_k\) is congruent to \(h\), and bounded above by
\((1-s)X_j+sX_k\), which is strictly below \(h\) in every coordinate.
This is impossible. Nor can a proper prefix meet the common endpoint
class. Thus two pure powers give \(N_j+N_k-3\) classes of length at
least two, and three pure powers give \(\sum_i N_i-5\). The latter
suffices since \(\sum_i N_i\ge q+2F_0\).

\paragraph{One remaining mixed word.}
Let \(W_i\) be mixed and \(W_j,W_k\) pure. Put
\(B_j=x_{ji}\), \(B_k=x_{ki}\), ordering the pure words so that
\(B_j\ge B_k\). Order the letters \(a\) of \(W_i\) by decreasing value of
\[
                         L(a)=h_j a_i-B_j a_j.
\]
Since \(L(X_i)=h_j h_i-B_j x_{ij}>0\), every nonempty prefix sum
\(P\) satisfies \(L(P)>0\). Indeed, the average of \(L\) on the
prefix is at least its average on the whole word.

We claim that a proper prefix of length at least two with
\begin{equation}\label{eq:asymmetric}
                    B_k<P_i<h_i-B_j
\end{equation}
misses both pure words. It misses \(W_k\) by \eqref{eq:middle}.
If it meets \(W_j\), its class must equal that of \(Q=t X_j\)
with \(0<t<1\), since it has neither the zero class nor the
common terminal class. The two exchanged words above remain strictly below
\(h_k\) in coordinate \(k\). The second has \(i\)-th coordinate
\((1-t)B_j+P_i<h_i\), so it must reach \(h_j\) in coordinate \(j\).
This forces \(P_j\ge t h_j\). The ordering then gives
\(h_j P_i>B_j P_j\ge t B_j h_j\), hence \(P_i>tB_j\).
The first exchanged word is now strictly below \(h_i\) as well.
As before the two words cannot both reach \(h_j\), a contradiction.

Taking first crossings of each integer from
\(\lfloor B_k\rfloor+1\) through \(h_i-B_j-1\) supplies at least
\(h_i-B_j-\lfloor B_k\rfloor-1\) new classes by
\eqref{eq:asymmetric}. Added to \(N_j+N_k-3\), this exceeds or equals
\(q-3\), since the difference is
\[
                         f_i+x_{jk}+x_{kj}-1\ge F_0-1\ge0.
\]
The count is complete.
\end{proof}

\section{The vertex Ap\'ery degree bound}\label{sec:vertex}

Let \(A=\{a_1,\ldots,a_n\}\) be a nonempty finite lattice configuration,
\(P=\conv(A)\), and \(V=\operatorname{vert}(P)\). Write \(d=\dim P\) and
\(c=n-d-1\). The volume \(e\) is normalized in the affine lattice
\(a_1+L\), where \(L=\sum_{a\in A}\Z(a-a_1)\). Translate by \(-a_1\)
and choose an integral basis for \(L\) to identify \(A\) with a subset
of \(\Z^d\). Put \(D(a)=(a,1)\) and let \(H\) be the additive monoid
generated by \(D(A)\). The degree of \(h\in H\) is its last coordinate,
and \(R_A=K[H]\) with this grading. Define the vertex Ap\'ery set by
\[
  \operatorname{Ap}_V(H)
  =\{h\in H : h-D(a)\notin H\ \text{for every }a\in V\}.
\]

Let \(Q_V=(x_a:a\in V)R_A\) be the ideal of the vertex monomials
and let \(\mathfrak m=(R_A)_+\). Each \(a\in A\) is a rational convex
combination of vertices, so a positive power of its monomial belongs
to \(Q_V\). Thus \(R_A/Q_V\) is finite dimensional, with basis the
monomials indexed by \(\operatorname{Ap}_V(H)\). Its last nonzero degree is
\[
  r_V=\max_{h\in\operatorname{Ap}_V(H)}\deg h.
\]
For the sumsets \(qA=\{a_{i_1}+\cdots+a_{i_q}:a_{i_j}\in A\}\), with
\(0A=\{0\}\), vanishing of the quotient in degree \(q\ge 1\) means
\(qA=V+(q-1)A\). This equality persists in larger degrees by adding
\(A\). The ideals \(Q_V\mathfrak m^r\) and \(\mathfrak m^{r+1}\)
are both generated in degree \(r+1\), so \(r_V\) is the reduction number
with respect to the fixed reduction \(Q_V\).

For a simplex \(P\), the bound \(r_V\le e-c\) is due to Hoa and
St\"uckrad~\cite[Theorem~1.1]{HoaStueckrad2003}. See
Hellus, Hoa, and St\"uckrad~\cite[pp.~69--70]{HellusHoaStueckrad2009}
for the natural vertex reduction and Nitsche~\cite[Remark~2.6]{Nit}
for the Ap\'ery formulation and a proof by counting congruence classes.
Related notions of \(B\)-minimality and finite quotient counts occur
in Granville, Shakan, and Walker~\cite[\S\S\,3--4 and 7]{GranvilleShakanWalker2021}.
For general \(P\), Granville, Smith, and Walker triangulate using
vertices of \(P\) and find congruent prefixes in their proof of a
monoid decomposition~\cite[Lemma~3.7]{GranvilleSmithWalker2024}.
Including the empty prefix in that argument gives \(r_V\le e-1\):
for a word of length \(e\), some simplex receives at least as many
letters as its lattice index. Two of its prefixes have the same class,
and their difference is a nonempty subword with nonnegative integral
simplex coordinates. This gives a vertex expression of the same length.
The proof below counts the classes of the configuration points and uses
a graph on the simplices whose class counts are saturated.

\begin{theorem}\label{thm:vertex-apery}
For every \(h\in\operatorname{Ap}_V(H)\) one has \(\deg h\le e-c\).
Equivalently, \(r_V\le e-c\).
\end{theorem}

\begin{proof}
Fix \(h\in\operatorname{Ap}_V(H)\) and write it as a word \(W\) of
\(p=\deg h\) letters from \(D(A)\). A subword uses a subset of the
positions of \(W\), and we also use the word to denote the sum of its
letters. Every nonempty subword belongs to \(\operatorname{Ap}_V(H)\):
an expression containing a vertex for the subword would give one for
\(h\) upon reinserting the other letters. In particular, the letters of
\(W\) are all lifts of nonvertices.

\paragraph{Triangulation and congruence classes.}
Choose a triangulation of \(P\) using only \(V\), for example by a
generic height lifting. Let \(\mathcal T\) be its set of full-dimensional
simplices, \(t=|\mathcal T|\), and \(v=|V|\).
The graph joining two full-dimensional simplices across a common facet
is connected. A segment between generic interior points of two simplices
crosses facets and avoids faces of codimension at least two. Ordering the
simplices along a rooted spanning tree in this graph, the first simplex
accounts for \(d+1\) vertices and each subsequent simplex introduces at
most one. For \(d=0\) there is just one simplex. In all cases,
\begin{equation}\label{eq:vertex-triangulation}
  t-1\ge v-d-1 .
\end{equation}

For \(\sigma\in\mathcal T\), let \(C_\sigma\) be the cone generated by
the lifts of its vertices and let \(L_\sigma\) be the lattice spanned over
\(\Z\) by those lifts. The lifts form a real basis. Its coefficients
are called the simplex coordinates, whose sum is the last coordinate.
A vector belongs to \(L_\sigma\) exactly when its simplex coordinates
are integral. The lifts of \(A\) generate \(\Z^{d+1}\), since \(D(0)\)
and the differences \(D(a)-D(0)\) do. Thus the order \(\delta_\sigma\)
of \(G_\sigma=\Z^{d+1}/L_\sigma\) is the normalized volume of
\(\sigma\), by the determinant formula, and
\(\sum_{\sigma\in\mathcal T}\delta_\sigma=e\).

Assign each point of \(A\setminus V\) to one full-dimensional simplex
that contains it. Let \(m_\sigma\) count the points assigned to
\(\sigma\), and let \(W_\sigma\) consist of the letters of \(W\)
corresponding to them. Write \(\ell_\sigma=|W_\sigma|\).
Each lift of a point assigned to \(\sigma\) has simplex coordinates in
\([0,1)\) summing to one. The \(m_\sigma\) lifts therefore represent
distinct nonzero classes of \(G_\sigma\). Reserve these classes and the
zero class.

A subword of degree at least two whose sum lies in \(C_\sigma\)
has an unreserved class. In the zero class its coordinates would be
nonnegative integers and give a vertex expression. In the class of an
assigned point, subtracting that point's lift would give integral
coordinates strictly greater than \(-1\), hence nonnegative. Their sum
would be positive, again giving an expression containing a vertex.
More generally, the sum of any nonempty subword whose simplex
coordinates are all strictly greater than \(-1\) lies outside
\(L_\sigma\), by the same integrality argument.

For any ordering of \(W_\sigma\), its prefixes of lengths
\(2,\ldots,\ell_\sigma\) have distinct unreserved classes. Indeed,
the difference of nested prefixes is a nonempty subword in \(C_\sigma\)
and lies outside \(L_\sigma\). With the reserved classes this gives
\[
  \mu_\sigma:=\delta_\sigma-m_\sigma-\ell_\sigma\ge 0 .
\]
If \(\ell_\sigma=0\), the reserved classes alone give \(\mu_\sigma\ge 1\).
Call \(\sigma\) saturated if \(\mu_\sigma=0\), and write \(s\) for the
number of saturated simplices. For each saturated simplex \(W_\sigma\)
is nonempty and the indicated prefixes exhaust the unreserved classes
in every ordering.

\paragraph{Counting across simplices.}
Choose one representative letter from each saturated simplex's word.
For any \(\tau\in\mathcal T\), let \(G(\tau)\) be the graph on the \(s\)
representative letters with an edge \(xy\) if \(x+y\in C_\tau\).
These graphs cover all edges of the complete graph because the
midpoint of the two underlying configuration points lies in a simplex
of \(\mathcal T\).

If \(\sigma\) is saturated, \(G(\sigma)\) is edgeless. First let \(x\)
be its own representative, and suppose \(x+y\in C_\sigma\) for another
representative \(y\). Order \(W_\sigma\) with \(x\) last. The subword
\(y+W_\sigma\) is in \(C_\sigma\) and has degree at least two. Its class
must equal that of a prefix of length at least two. If the prefix is
proper, the remaining suffix contains \(x\). Adding \(y\) to that suffix
gives a nonempty subword in \(C_\sigma\cap L_\sigma\), a contradiction.
If the prefix is the full word, \(y\in L_\sigma\).
Since \(x+y\in C_\sigma\) and every simplex coordinate of \(x\) is less
than one, every simplex coordinate of \(y\) is greater than \(-1\),
again a contradiction. Now suppose \(x,y\) are both other
representatives and \(x+y\in C_\sigma\). Adding to \(x+y\) each prefix
of \(W_\sigma\), including the empty prefix, gives \(\ell_\sigma+1\)
distinct unreserved classes. Distinctness follows by taking differences
of nested prefixes as above. A saturated simplex has only
\(\ell_\sigma-1\) unreserved classes.

Fix an unsaturated simplex \(\tau\) and any partition of \(G(\tau)\)
into cliques \(K\), allowing singletons. We claim
\begin{equation}\label{eq:vertex-clique-classes}
  \mu_\tau\ge 1+\sum_K(|K|-1).
\end{equation}
In a clique, the sum of any \(k\ge 2\) letters is in \(C_\tau\),
since it is \(1/(k-1)\) times the sum of their pairwise sums.
If a clique contains at least three letters, each letter has all
simplex coordinates strictly greater than \(-1\). Otherwise, for a
letter \(x\) with a coordinate at most \(-1\), choose two other letters
\(y,z\) from the clique. The same coordinate of each of \(y,z\) is at
least one because \(x+y,x+z\in C_\tau\). The degree-two vector \(y+z\)
lies in \(C_\tau\) and has this coordinate at least two, so it is twice
the corresponding vertex lift. This contradicts the subword property.

Discard the singleton cliques. If no clique remains,
\eqref{eq:vertex-clique-classes} is just \(\mu_\tau\ge 1\).
Otherwise order the cliques and the letters in each clique arbitrarily.
Traverse the cliques in order, adding the first two letters of each
clique in one step, then its remaining letters one at a time. Afterward
append \(W_\tau\) one letter at a time. The clique letters are drawn from
saturated simplices, so none is a position of \(W_\tau\).
Each cumulative sum is in \(C_\tau\) and has degree at least two.
The difference between a later and an earlier cumulative sum is a
nonempty subword. If both sums end in the same clique this difference
is a segment of that clique. Otherwise it can contain a tail of the
earlier clique, complete cliques, and an initial segment of the later
clique or a segment of \(W_\tau\). All clique portions of length at
least two, and all portions of \(W_\tau\), lie in \(C_\tau\).
At most one clique portion can be a single letter, since the first
step of every clique uses two letters. Such a single letter comes
from a clique of size at least three, so its simplex coordinates are
strictly greater than \(-1\). Therefore the difference has all simplex
coordinates strictly greater than \(-1\) and lies outside \(L_\tau\).
The \(\ell_\tau+\sum_K(|K|-1)\) cumulative sums have distinct
unreserved classes. Adding the \(m_\tau+1\) reserved classes proves
\eqref{eq:vertex-clique-classes}.

\paragraph{Combining the graph bounds.}
Suppose a family of graphs \(G_j\) on \(s\ge 1\) vertices covers the
complete graph, and let \(\rho_j\) be the maximum of \(\sum_K(|K|-1)\)
over clique partitions of \(G_j\). Then
\begin{equation}\label{eq:vertex-graph-cover}
  \sum_j\rho_j\ge s-1 .
\end{equation}
We prove this by induction, starting with \(s=1\). Deleting a vertex
cannot increase any \(\rho_j\), since a partition of the remaining
vertices can be extended by a singleton. If some deletion decreases
one of the values, apply induction on the remaining vertices and add
back the decrease of at least one. Otherwise deletion of any vertex
leaves every \(\rho_j\) unchanged. Fix a vertex \(u\) and an optimal
clique partition of \(G_j-u\). Its \(s-1-\rho_j\) cliques each contain
a nonneighbor of \(u\), since inserting \(u\) in an existing clique
would give a partition of \(G_j\) with fewer than \(s-\rho_j\) cliques.
Hence \(\deg_{G_j}u\le \rho_j\). Summing the degrees over the covering
graphs gives \eqref{eq:vertex-graph-cover}.

If \(s\ge 1\), the graphs for the unsaturated simplices already cover
the complete graph, because the other graphs are edgeless. Combining
\eqref{eq:vertex-clique-classes} and \eqref{eq:vertex-graph-cover} gives
\[
  e-(n-v)-p
  =\sum_{\sigma\in\mathcal T}\mu_\sigma
  \ge (t-s)+(s-1)=t-1 .
\]
When \(s=0\), every \(\mu_\sigma\) is at least one, so the same lower
bound holds. Using \eqref{eq:vertex-triangulation}, we conclude
\[
  p\le e-(n-v)-(t-1)\le e-(n-v)-(v-d-1)=e-c .
\]
\end{proof}

\begin{remark}
The bound is attained for nonsimplicial configurations. For an integer
\(b\ge 2\), take
\[
  A=\{(0,0),(b,0),(0,1),(1,1),(1,0)\}.
\]
The difference lattice is \(\Z^2\), the four vertices form a trapezoid
of normalized area \(e=b+1\), and \(c=2\). The vector
\((b-1,0,b-1)\) is the sum of \(b-1\) copies of \(D(1,0)\).
Any expression has \(b-1\) letters. Its second coordinate rules out
\((0,1),(1,1)\), and its first coordinate rules out \((b,0)\).
Achieving first coordinate \(b-1\) with \(b-1\) remaining letters
forces every letter to be \(D(1,0)\). Thus the vector belongs to
\(\operatorname{Ap}_V(H)\) and has degree \(e-c\).
\end{remark}

The quotient \(R_A/Q_V\) is the zeroth Koszul homology for the
vertex monomials. It also records the degrees of minimal homogeneous
generators of \(R_A\) over the polynomial ring
\(K[x_a:a\in V]\) acting by those monomials, since any graded
basis of the quotient lifts to such a generating set. Theorem
\ref{thm:vertex-apery} gives this zeroth bound. Bounds in positive
homological degrees are still needed for the regularity problem.

\section{Bounds in arbitrary dimension}
We return to the matrix \(\mathcal D\) from Section~\ref{sec:intro}.
The case \(c=0\) gives a polynomial ring, so assume \(c>0\).

\begin{theorem}\label{thm:main}
There is a single \(M\in\N^n\) with \(\sum_i M_i\le 2c^2e\) such that
for every \(\prec\) and \(p\), the implication
\[
 \Tor^S_p(S/J_\prec,K)_b\ne0\quad\Longrightarrow\quad
 0\le b\le M
\]
holds in the fine grading, coordinate by coordinate.
In the grading by \(\mathcal D\), any degree of nonzero \(\Tor^S_p(R_A,K)\)
equals \(\mathcal D b\) for some such \(b\).
In particular all total shifts of both quotients are at most \(2c^2e\), and
\[
 \reg R_A\le\reg(S/J_\prec)\le 2c^2e-1\le 2e(e-1)^2-1.
\]
\end{theorem}

Call a coordinate active if some real affine relation on \(A\) has a
nonzero entry there. This agrees with the definition using integral
relations, by rational row reduction. The inactive coordinates are
the apices of iterated pyramids and give free polynomial variables.

\begin{theorem}\label{thm:active}
The number \(m(A)\) of active coordinates is at most \(2e\).
Equality is attained at every integer \(e\ge2\).
\end{theorem}

Sturmfels \cite[Theorem 4.5 and Lemma 4.6]{Stu} bounds the
regularity of the ideal by \(nce\), using the degree bound \(ce\)
for primitive binomials. Caviglia and Hilmer
\cite[Theorem 3.6]{CH} give the bound \(e^e(e-1)\) for the ideal over
an algebraically closed field. Already the classical estimates give
a polynomial bound after eliminating free variables. Indeed \(c\)
independent circuits of degrees at most \(e\) involve at most \(2ce\)
coordinates and span the relation space. Deleting all other coordinates
preserves codimension and regularity, as well as volume since each deleted
apex has lattice height one in the current difference lattice.
This yields \(2c^2e^2\) for the ideal from the estimate \(nce\).
Theorem~\ref{thm:main} uses the dimension of the relation space directly
and controls the least common multiple over all orders.

\subsection{A common bound on exponents}

\begin{lemma}\label{lem:box}
Let \(\mathcal V\subset\R^n\) be finite and of linear rank \(r\), with
\(\|v\|_1\le 2D_0\) for each member. There are \(r\) members \(p_1,\dots,p_r\)
such that
\[
 |v_j|\le B_j:=\sum_{i=1}^r |(p_i)_j|,\qquad
 \sum_j B_j\le 2rD_0.
\]
\end{lemma}
\begin{proof}
For \(r=0\) take the empty sum. Otherwise fix coordinates in the span
and maximize the absolute determinant of an \(r\)-tuple of members.
The determinant is nonzero. Replacing any column by \(v\) does not
increase its absolute value. Cramer's rule bounds each coefficient of
\(v\) in this basis by one in absolute value. The triangle inequality
gives the first assertion, and summing the basis norms gives the second.
\end{proof}

Write \(V=\ker_{\R}\mathcal D\). A circuit is a nonzero vector in \(V\) of
inclusion-minimal support, scaled to integral relatively prime entries.
An integral \(g\in V\setminus\{0\}\) is primitive if it is not the sum
of two nonzero integral vectors of \(V\) conforming to its signs.
Conformity means that zeros must stay zero and other entries may
keep their sign or become zero. Homogeneity gives
\(\|g\|_1=2\sum_j g_j^+\).

\begin{lemma}\label{lem:classical}
Every circuit has \(\ell_1\)-norm at most \(2e\).
Each primitive relation is a sum of at most \(c\) positive real
multiples of circuits conforming to its signs, with each coefficient
at most one.
\end{lemma}
\begin{proof}
We give the details of the estimates in
\cite[formulas (4.4)--(4.5)]{Stu}.
On a circuit support the relation space is a line, since two independent
relations would permit canceling a nonzero coordinate. Extend its
columns by rank-increasing additions to a set of \(d+2\) columns of
rank \(d+1\). Their signed cofactor vector is a nonzero integral
multiple of the circuit (extended by zeros). For each positive circuit
entry \(g_j\), omitting column \(j\) gives a simplex of normalized
volume at least \(g_j\). These simplices have pairwise disjoint
interiors. Two interior representations of the same point, extended
by zeros, would differ with opposite signs at the two omitted indices,
although that difference must be a multiple of the circuit. Summing
volumes proves the first assertion.

For the second, start with a nonzero relation and find among the
nonzero real relations conforming to its signs one of minimal support.
It lies on a circuit line. Otherwise one can move along an independent
relation on that support until the first coordinate vanishes, retaining
all sign constraints and a nonzero vector. Subtract the largest positive
multiple of the resulting conforming circuit allowed by the signs.
The remaining support has a relation space of strictly smaller dimension,
since a coordinate nonzero on the preceding relation space is now
forced to vanish. Iterating uses at most \(c\) circuits.
If a coefficient exceeds one for a primitive input, subtracting just
one copy of that circuit leaves a nonzero integral conforming relation,
a contradiction.
\end{proof}

The circuit family is finite, by uniqueness up to sign on each minimal
support. Apply Lemma~\ref{lem:box} to this family with \(D_0=e\) and
\(r\le c\). Lemma~\ref{lem:classical} now gives a common integral bound
for every primitive relation \(g\),
\[
 |g_j|\le M_j:=c B_j,\qquad \sum_j M_j\le2c^2e.
\]
Equivalently, one can apply Lemma~\ref{lem:box} directly to the finite
family of primitive relations using \(D_0=ce\). This gives the refined
bound \(2cG\) when the largest primitive degree \(G\) is known.

\subsection{From exponents to shifts}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Each \(\mathcal D\)-fiber of monomials is finite by its last coordinate.
Its smallest monomial is the unique standard one. Indeed any other
monomial differs from it by a binomial in the kernel, and coefficients
in each fiber sum to zero for every polynomial in the kernel.

Let \(x^u\) be a minimal generator of \(J_\prec\), and \(x^v\) the
smallest monomial in its fiber. They are coprime, since a common
factor could be canceled, contradicting minimality. The vector
\(u-v\) is primitive. Otherwise a conforming decomposition factors
the two monomials into two pairs of positive equal degrees within
each pair. In at least one pair the first monomial is larger than
the second, giving a proper divisor of \(x^u\) in \(J_\prec\).
Consequently \(u_j\le M_j\) for every \(j\).

In fine degree \(b\in\N^n\) the Koszul complex on the variables for
\(S/J_\prec\) has one basis vector for each
\(F\subseteq\operatorname{supp} b\) with
\(x^{b-\mathbf 1_F}\notin J_\prec\), in homological degree \(|F|\).
If \(b_j>M_j\), toggling \(j\) preserves this test since it preserves
divisibility by every minimal generator. Exterior multiplication by
the \(j\)-th basis vector, with the coefficient monomial adjusted to
keep degree \(b\), contracts the complex. This proves the assertion
in the fine grading.

In a fixed \(\mathcal D\)-degree, use standard monomials also as a basis for the
coefficients of the Koszul complex of \(R_A\). Filter the basis vectors
\(x^u\otimes e_F\) by the order on \(x^{u+\mathbf 1_F}\).
A differential term stays at the same level if its coefficient is
standard, and otherwise drops strictly when reduced to the smallest
monomial in its fiber. Hence the associated graded complex is the
corresponding direct sum of fine degrees for \(S/J_\prec\).
The filtration is finite. Vanishing of homology in degree \(p\) on
all these levels implies vanishing on the original complex, by removing
the highest level of a cycle with a lifted boundary and iterating.
This proves the comparison of shifts and of regularities.
Positive homological degrees subtract at least one from the total
degree, and zeroth homology occurs only in degree zero.

Finally \(e\ge c+1\). Triangulate using all points of \(A\), for instance
by lifting to a paraboloid and making a sufficiently small generic
perturbation of the heights. Strict supporting planes at the lifted
points persist, and genericity makes lower cells simplicial.
The full-dimensional simplices are connected across facets, as seen
by joining generic interior points by a segment avoiding the skeleton
of codimension two. In a spanning-tree traversal the first simplex
uses \(d+1\) points and each subsequent simplex adds at most one.
There are at least \(c+1\) simplices, each of integral positive volume.
\end{proof}

The common monomial can require quadratic degree even on a curve.
For prime \(e\) take \(A=\{0,1,\ldots,e\}\), indexing variables from
zero. For any \(1\le i<e\), order all variables except \(x_0,x_i,x_e\)
first in lexicographic order and put \(x_i\) next. Then
\(x_i^e-x_0^{e-i}x_e^i\) has initial term \(x_i^e\).
No smaller positive power \(x_i^k\) is an initial term. Any smaller
monomial in the same fiber would use only \(x_0,x_i,x_e\), forcing
\(e\mid i(k-u_i)\) for its exponent \(u_i<k<e\).
Thus \(x_i^e\) is a minimal generator and appears in the first Tor
of this initial quotient. A common bound must have total degree at
least \(e(e-1)\).

\subsection{Counting active coordinates}

\begin{proof}[Proof of Theorem~\ref{thm:active}]
Induct on the number of points. An affinely independent configuration
has no active coordinates. Otherwise choose a vertex \(a\) of the
convex hull that is active. Such a vertex exists because the vertices
affinely span \(A\). If they are independent then any additional point
has a barycentric expression activating at least one of them, and
if dependent they already have a relation.

Put \(A_0=A\setminus\{a\}\). Activity ensures that \(A_0\) still
affinely spans the same space. Write \(e_0\) for its volume in its own
lattice \(L_0\), and \(k=[L:L_0]\). The old hull has volume \(ke_0\)
in \(L\), so \(e>ke_0\) since \(a\) is a vertex.
For each inactive \(j\) of \(A_0\) there is a unique affine function
\(t_j\) equal to one at that point and zero at every other old point.
The opposite face \(t_j=0\) is a facet, and \(k t_j(a)\) is integral
because the linear part of \(t_j\) takes integral values on \(L_0\).
Precisely the old inactive points with \(t_j(a)\ne0\) become active,
as follows by applying \(t_j\) to a relation expressing \(a\) in
old points. Put
\[
 P=\sum_j (k t_j(a))^+,\qquad N=\sum_j (-k t_j(a))^+,\qquad
 H=\max\{P,k+N\},
\]
where the sums run over old inactive points. Then
\[
 m(A)-m(A_0)\le 1+P+N\le 2H.
\]
Coning a facet \(t_j=0\) to \(a\) gives volume
\(ke_0|t_j(a)|\) by the ratio of heights.
The cones on the negative side are outside the old hull and have
disjoint interiors, giving \(e\ge(k+N)e_0\).
Those on the positive side also have pairwise disjoint interiors
inside the new hull, giving \(e\ge P e_0\).
In fact, along a generic ray from \(a\) meeting the old hull,
the two types of facets contain respectively the first and last
boundary intersections. Thus \(e\ge H e_0\).

If \(e_0=1\), the old configuration is affinely independent by the
triangulation count, so \(m(A)\le2H\le2e\).
If \(e_0\ge2\) and \(H\ge2\), then
\(e-e_0\ge(H-1)e_0\ge H\). For \(H=1\) we still have
\(e-e_0\ge1\) by strict enlargement and integrality.
In each of these latter cases induction gives \(m(A)\le2e\).

For sharpness take \(A=\{0,1\}\times\{0,f_1,\ldots,f_{e-1}\}\)
with \(f_i\) the standard basis in \(\Z^{e-1}\).
Every point occurs in a rectangle relation, the difference lattice
is full, and the normalized volume is \(e!/(e-1)!=e\).
\end{proof}

\begin{corollary}
For \(c>0\) the projective dimensions over \(S\) of \(S/J_\prec\)
and \(R_A\) are at most \(2e\), and that of \(R_A\) is at most
\(2e-1\).
\end{corollary}
\begin{proof}
Minimal initial generators involve only active coordinates by the
coprimality argument above, and the toric ideal itself is extended
from the same variables by canceling common factors in binomials.
Polynomial extension preserves the minimal resolution by flatness.
Over the active variables the Koszul complex has length \(m(A)\).
Its top homology for the toric ring vanishes since the latter is
a domain and each variable is nonzero there.
\end{proof}

\section{Unbounded overlap in a single Ap\'ery class}\label{sec:nitsche}

We give a family of monomial curves for which the overlap bound in
\cite[Conjecture~2.10]{Nit} fails by an arbitrarily large amount.
The two elements witnessing the failure have a third Ap\'ery element
strictly between them.  This distinction matters because the proof of
the regularity bound for curves uses only adjacent pairs.

We use the published numbering in \cite{Nit}.  The conjecture also
appears as Conjecture~2.10 in arXiv:1110.0423v2.
In this section fix a positive integer \(r\) and let \(B\subseteq\N^2\) be generated by points of
coordinate sum \(r\), including \(e_1=(r,0)\) and \(e_2=(0,r)\).
Write \(A_0=\N e_1+\N e_2\) and set
\[
 B_{A_0}=\{w\in B : w-a\notin B\ \text{for every }a\in A_0\setminus\{0\}\}.
\]
Put \(w\sim w'\) if \(w-w'\in r\Z^2\), and write
\(\deg w=(w_1+w_2)/r\) for \(w\in\N^2\).  Within each congruence class, the elements
of \(B_{A_0}\) are precisely the coordinatewise minimal elements of \(B\).

For \(0\ne x\in B\), let \(\Lambda_x\) be the set of ordered
factorizations of \(x\) into the given generators.  These are the
full-length sequences of \cite[Definition~2.2 and Remark~2.3]{Nit}.
Every such sequence ends at zero, and each remainder of an ordered
factorization belongs to \(B\).  Write \(x(\lambda,i)\) for the
remainder after removing the first \(i\) terms of \(\lambda\).
Following \cite[Definitions~2.7 and~2.9]{Nit}, put
\begin{align*}
 \Delta(\lambda,\nu)
   &=\{(i,j) : 0\le i\le\deg x,\ 0\le j\le\deg y,\
                      x(\lambda,i)\sim y(\nu,j)\},\\
 \delta(x,y)
   &=\min_{\lambda\in\Lambda_x,\ \nu\in\Lambda_y}
                   \bigl(\lvert\Delta(\lambda,\nu)\rvert-2\bigr),\\
 h(x,y)&=(\min(x_1,y_1),\min(x_2,y_2)).
\end{align*}
For nonzero \(x,y\in B_{A_0}\) with \(x\sim y\),
\cite[Conjecture~2.10]{Nit} predicts
\(\delta(x,y)\le\deg h(x,y)-1\).

\begin{proposition}\label{prop:nitsche-overlap}
For any integer \(k\ge2\), take
\[
 r=12k+1,\qquad a=(r-3,3),\qquad b=(2,r-2),\qquad
 B=\langle e_1,e_2,a,b\rangle .
\]
Let \(n=6k\), \(m=3k+1\), \(x=na\) and \(y=mb\).
Then \(x,y\) are nonzero congruent elements of \(B_{A_0}\) with
\[
 \deg h(x,y)=2,\qquad \delta(x,y)=k .
\]
\end{proposition}

\begin{proof}
The four generators are distinct and the entries of \(a,b\) have
greatest common divisor one.  These are the homogeneous coordinates
of the configuration \(\{0,2,r-3,r\}\) under
\((p,q)\mapsto(p,rq-p)\).  The difference lattice is \(\Z\)
since \(r\) is odd.  Thus the curve has degree \(r\) and codimension two.
The equality \(3n+2m=2r\) gives
\[
 x-y=((n-2)r,-(m-2)r),\qquad h(x,y)=(2m,3n),
\]
which proves congruence and the stated degree.

In any expression \(x=ua+vb+s e_1+t e_2\) with nonnegative integral
coefficients, the second coordinate gives \(u\le n\) and \(v\le1\)
since \(3n<2(r-2)\).  We also have
\[
 3(n-u)+2v\equiv0\pmod r,\qquad 0\le 3(n-u)+2v<2r.
\]
If \(v=1\), the middle expression is positive and congruent to \(2\)
modulo \(3\), so it cannot equal \(r\equiv1\pmod 3\).
Thus \(v=0\) and \(u=n\) since \(\gcd(3,r)=1\) and \(n<r\).
For \(y\), the first coordinate \(2m<r-3\) excludes \(a\).
The coefficient \(v\) of \(b\) satisfies \(v\le m\) and
\(2v\equiv2m\pmod r\), whence \(v=m\).
In both cases the vertex coefficients vanish.  This proves
membership in \(B_{A_0}\) and shows that each ordered factorization
is unique.

Writing \(u=n-i\) and \(v=m-j\) for the remaining numbers of terms,
we identify \(\Delta\) for the unique pair of factorizations with
the set of integer solutions of
\[
 0\le u\le n,\qquad 0\le v\le m,\qquad 3u+2v\equiv0\pmod r .
\]
The two corners give the values \(0\) and \(2r\), each exactly once.
The remaining solutions have \(3u+2v=r\).  Since \(v\equiv2\pmod 3\),
the complete list is
\[
 (u,v)=(4k-1-2j,2+3j),\qquad 0\le j\le k-1 .
\]
All \(k\) points lie in the open rectangle.  Removing the two corners
therefore gives \(\delta(x,y)=k\).
\end{proof}

Since the ordered factorizations are unique, this family also
disproves the bound for every pair of factorizations proposed
immediately after the conjecture and revisited in
\cite[Remark~4.11]{Nit}.  The interior solutions are strictly
increasing in one index and strictly decreasing in the other.
Thus the crossless case of \cite[Proposition~2.24]{Nit} does
not apply.

\begin{proposition}\label{prop:nitsche-middle}
The class of \(x\) in \(B_{A_0}\) consists of \(x,z,y\), where
\(z=(2k+1)a+2b\).  After subtracting \(h=h(x,y)\) and dividing
by \(r\), their respective exponent vectors are
\[
 (6k-2,0),\qquad (2k,1),\qquad (0,3k-1).
\]
\end{proposition}

\begin{proof}
Every minimal element of the class is of the form \(ua+vb\).
If \(u\ge n\) or \(v\ge m\), it dominates \(x\) or \(y\),
respectively, and hence must equal that endpoint.
In the remaining range \(0\le u<n,\ 0\le v<m\), congruence requires
\[
 3u-2v\equiv3n\pmod r,\qquad -2m<3u-2v<3n .
\]
The endpoints of the interval are congruent and its length is \(2r\).
Consequently \(3u-2v=3n-r=6k-1\), whose solutions in the indicated
range are
\[
 (u,v)=(2k+1+2j,2+3j),\qquad 0\le j\le k-1 .
\]
Since \(2a+3b=2e_1+3e_2\), the corresponding elements are
\(z+j(2e_1+3e_2)\).  Only \(z\) can be minimal among them.
Direct subtraction gives the three displayed exponent vectors.
They are pairwise incomparable, and every element of the class
dominates a minimal one by descent in degree.  Thus all three
candidates are minimal.
\end{proof}

In particular \(x,y\) are nonadjacent in the sense of
\cite[Definition~4.3]{Nit}.  The bound for adjacent pairs in
\cite[Proposition~4.9]{Nit} still applies, as does the monomial
curve theorem deduced from it and Proposition~4.6 in
\cite[Theorem~4.10]{Nit}.

The monomial ideal assigned to this class in \cite[Section~2]{Nit} is
\[
 (U^{6k-2},\,U^{2k}V,\,V^{3k-1}).
\]
If \(f_x,f_z,f_y\) denote the corresponding free generators, then
\begin{align*}
 V^{3k-1}f_x-U^{6k-2}f_y
 &=V^{3k-2}(Vf_x-U^{4k-2}f_z)\\
 &\quad+U^{4k-2}(V^{3k-2}f_z-U^{2k}f_y).
\end{align*}
Both coefficients on the right belong to \((U,V)\), so the endpoint
relation is nonminimal.  The unbounded overlap in
Proposition~\ref{prop:nitsche-overlap} therefore gives no violation
of the Eisenbud--Goto bound.

\paragraph{AI disclosure and formal verification.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI's Codex, using GPT models, developed the arguments, drafted
the paper, implemented the Lean proofs and performed internal checks.
The accompanying files use Lean~4.33.1 and Mathlib.
The file \texttt{D1Box.lean} proves the maximal determinant basis estimate,
the existence of the common real coordinate bound in
Lemma~\ref{lem:box} and its application to sums of at most \(c\)
vectors with coefficients of absolute value at most one.
The file \texttt{T3.lean} formalizes the exchange argument excluding
collisions of subwords in Section~\ref{sec:triangles}, under explicit
hypotheses on the semigroup, the congruence classes and the coordinates.
These are partial verifications. The complete counting and homological
arguments, the passage from lattice configurations to these hypotheses,
the circuit and volume arguments, and the counterexamples are proved
in the text.

\end{document}